\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,mathtools,booktabs,enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Cordiality of All Powers of Paths},pdfauthor={Chea Luke Berg},
 pdfkeywords={cordial labeling, power of a path, balanced cut, interpolation}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\DeclareMathOperator{\cut}{cut}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\Gc}{\overline{G}}
\newcommand{\Hc}{\overline{H}}
\newcommand{\Calt}{C_{\mathrm{alt}}}
\newcommand{\w}[1]{\mathtt{#1}}

\title[Cordiality of all powers of paths]{Cordiality of All Powers of Paths}
\author{Chea Luke Berg}
\address{Independent Researcher, New Port Richey, Florida, USA}
\email{chealuke91@gmail.com}
\urladdr{https://orcid.org/0009-0001-5957-0898}
\date{}
\dedicatory{\upshape December 30, 2026}

\begin{document}
\begin{abstract}
We prove the conjecture of Youssef and Elsakhawai on the cordiality of powers of paths: for integers $n\ge 4$ and $2\le k\le n-1$, the graph $P_n^k$ is cordial if and only if $n\ge k+1+\lceil\sqrt{k-2}\,\rceil$. Necessity was known; the conjectured sufficiency was known only for $2\le k\le 9$. The proof reserves a pair of oppositely labeled vertices whose interchange changes the cut size by exactly one. This compensates for the two-unit jumps that occur when labels are exchanged along the path, and it gives an exact interpolation lemma for balanced cuts. Explicit labelings of low and high cut size then give a constructive proof for every admissible pair $(n,k)$. When the inequality fails, we determine the exact distance from cordiality: the least possible difference between the two edge label counts of a balanced labeling is $\lfloor n/2\rfloor-\binom{n-k}{2}$.
\end{abstract}
\maketitle

\section{Introduction}

For a finite simple graph $G=(V,E)$, a binary labeling $f\colon V\to\{0,1\}$ induces the edge label $\abs{f(u)-f(v)}$ on each edge $uv\in E$. The labeling is \emph{cordial} if the numbers of vertices labeled $0$ and $1$ differ by at most one and the numbers of edges labeled $0$ and $1$ differ by at most one. A graph is cordial if it has a cordial labeling. Cahit introduced this notion in~\cite{Cahit}.

The $k$th power $P_n^k$ of the path on $n$ vertices has vertex set $\{1,\dots,n\}$, with $i$ and $j$ adjacent when $1\le\abs{i-j}\le k$. Seoud and Abdel Maqsoud~\cite{SeoudMaqsoud} characterized the cordiality of the second, third and fourth powers. In 2010, Youssef and Elsakhawai~\cite[Proposition~3.4]{YoussefElsakhawai} used the extremal edge bound of Du~\cite{Du} to prove that, for $n\ge 4$ and $2\le k\le n-1$,
\[
 P_n^k\text{ cordial}\quad\Longrightarrow\quad n\ge k+1+\ceil{\sqrt{k-2}\,}.
\]
They conjectured that this necessary condition is also sufficient~\cite[p.~171]{YoussefElsakhawai}. They noted that the results of~\cite{SeoudMaqsoud} confirm the conjecture for $k=2,3,4$, and their Theorem~3.5 confirms it for $5\le k\le 9$.

Several related papers treat individual powers, or joins and unions of fixed powers of paths. Diab~\cite{Diab} studied second powers, Elrokh and Rabie~\cite{ElrokhRabie} fourth powers, and Elsakhawy~\cite{Elsakhawy} and Elsakhawy and Diab~\cite{ElsakhawyDiab} third powers; the classification of the third power itself is also given in~\cite{Elsakhawy}. The fifth power was treated again by Abd El-hay, Alsatami and Elrokh~\cite{AbdElhay}. The twenty-ninth edition of Gallian's survey~\cite[pp.~95--96]{Gallian}, dated November~6, 2026, records the general statement as a conjecture, confirmed for $k=5,6,7,8,9$.

We prove the conjecture for every $k$.

\begin{theorem}\label{thm:main}
For integers $n\ge 4$ and $2\le k\le n-1$,
\[
 P_n^k\text{ is cordial}\quad\Longleftrightarrow\quad n\ge k+1+\ceil{\sqrt{k-2}\,}.
\]
\end{theorem}

The argument also measures how far the remaining powers are from being cordial. Call a binary labeling \emph{balanced} if its two vertex label counts differ by at most one.

\begin{theorem}\label{thm:defect}
Let $n\ge4$ and $2\le k\le n-1$, put $a=n-k-1$, and suppose that $n<k+1+\lceil\sqrt{k-2}\,\rceil$. Over all balanced labelings of $P_n^k$, the minimum absolute difference between the numbers of edges labeled $0$ and $1$ equals
\[
 \floor{\frac n2}-\frac{a(a+1)}2 ,
\]
and this number is at least $2$.
\end{theorem}

\subsection*{Outline of the method}
The proof has four parts, used in the following order.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item \emph{Complementary count} (Section~\ref{sec:cut}). Cordiality is rewritten as a statement about one integer, the cut size of a balanced labeling. Passing to the complementary graph, which has only $a(a+1)/2$ edges, gives the exact lower bound for that integer and hence necessity.
\item \emph{Paired interpolation} (Section~\ref{sec:interp}). Exchanging the labels of two consecutive vertices of $P_n^k$ can change the cut size by two, so a path of such exchanges may jump over the required value. We reserve one pair of oppositely labeled vertices whose interchange changes the cut size by exactly one. Its two orientations fill the gaps.
\item \emph{Two explicit ranges} (Sections~\ref{sec:dense} and~\ref{sec:sparse}). For $n\le 2k$ and for $n\ge 2k+1$ we give a labeling of low cut size and a labeling of high cut size, both compatible with the reserved pair.
\item \emph{Small cases} (Section~\ref{sec:small}). Four pairs $(n,k)$ not covered by the sparse construction are settled by explicit labelings.
\end{enumerate}
Section~\ref{sec:defect} proves Theorem~\ref{thm:defect}. Section~\ref{sec:construct} turns the proof into a finite procedure and works through two examples. Section~\ref{sec:scope} states what is and is not proved here.

\section{Cut formulation and the necessary condition}\label{sec:cut}

Let $G=P_n^k$ with $n\ge4$ and $2\le k\le n-1$, and write
\[
 m=\floor{n/2},\qquad e=\abs{E(G)},\qquad a=n-k-1\ge 0 .
\]
For each $j$ with $1\le j\le k$ there are $n-j$ edges $\{i,i+j\}$ of distance $j$. Hence
\begin{equation}\label{eq:e}
 e=\sum_{j=1}^{k}(n-j)=kn-\frac{k(k+1)}2 .
\end{equation}

Interchanging the labels $0$ and $1$ at every vertex leaves all edge labels unchanged. We may therefore assume that every balanced labeling has exactly $m$ zeros and $n-m$ ones. For a graph $H$ on the vertex set of $G$ and a labeling $f$, define
\[
 \cut_H(f)=\sum_{ij\in E(H)}\abs{f(i)-f(j)} .
\]
This is the number of edges of $H$ labeled $1$; we say that these edges are \emph{cut}. The two edge label counts of $G$ are $\cut_G(f)$ and $e-\cut_G(f)$. Thus a balanced labeling $f$ is cordial exactly when
\begin{equation}\label{eq:cordial}
 \abs{2\cut_G(f)-e}\le 1 .
\end{equation}

\subsection*{The complementary graph}
The edges of the complement $\Gc$ are the pairs at distance $k+1,\dots,n-1$. Their number is
\begin{equation}\label{eq:M}
 M=\binom n2-e=\sum_{j=k+1}^{n-1}(n-j)=1+2+\dots+(n-k-1)=\frac{a(a+1)}2 .
\end{equation}
In the complete graph, a labeling with $m$ zeros and $n-m$ ones cuts exactly
\[
 C=m(n-m)
\]
edges. Every pair of vertices is an edge of exactly one of $G$ and $\Gc$, so
\begin{equation}\label{eq:comp}
 \cut_G(f)+\cut_{\Gc}(f)=C .
\end{equation}
Since $\cut_{\Gc}(f)\le M$, every balanced labeling satisfies
\begin{equation}\label{eq:lower}
 \cut_G(f)\ge C-M .
\end{equation}

\begin{lemma}\label{lem:identity}
One has $2C-\binom n2=m$, and consequently $2(C-M)-e=m-M$.
\end{lemma}
\begin{proof}
If $n=2m$, then $C=m^2$ and $2C-\binom n2=2m^2-m(2m-1)=m$. If $n=2m+1$, then $C=m(m+1)$ and $2C-\binom n2=2m(m+1)-(2m+1)m=m$. Since $e=\binom n2-M$,
\[
 2(C-M)-e=2C-2M-\binom n2+M=m-M. \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:criterion}
The following statements are equivalent:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $n\ge k+1+\lceil\sqrt{k-2}\,\rceil$;
\item $a^2\ge k-2$;
\item $m-M\le 1$;
\item $C-M\le\lceil e/2\rceil$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(a)$\Leftrightarrow$(b).} Statement (a) says $a\ge\lceil\sqrt{k-2}\,\rceil$. As $a$ is an integer, this is the same as $a\ge\sqrt{k-2}$, and as $a\ge 0$ it is the same as $a^2\ge k-2$.

\emph{(b)$\Leftrightarrow$(c).} By \eqref{eq:M}, statement (c) is equivalent to
\begin{equation}\label{eq:aa}
 a(a+1)\ge 2m-2 .
\end{equation}
Recall that $n=k+a+1$. If $n$ is odd, then $2m=n-1=k+a$, and \eqref{eq:aa} reads $a^2+a\ge k+a-2$, which is $a^2\ge k-2$. If $n$ is even, then $2m=n=k+a+1$, and \eqref{eq:aa} reads $a^2\ge k-1$. In this case $k+a=n-1$ is odd, so $a$ and $k$ have opposite parity. Since $a^2$ has the parity of $a$, the integers $a^2$ and $k-2$ have opposite parity, and $a^2=k-2$ is impossible. Therefore $a^2\ge k-1$ and $a^2\ge k-2$ are equivalent for even $n$ as well.

\emph{(c)$\Leftrightarrow$(d).} By Lemma~\ref{lem:identity}, (c) is equivalent to $2(C-M)\le e+1$, that is, to $C-M\le (e+1)/2$. Since $C-M$ is an integer, this is equivalent to $C-M\le\lfloor (e+1)/2\rfloor=\lceil e/2\rceil$.
\end{proof}

\begin{proposition}[Necessity]\label{prop:nec}
If $P_n^k$ is cordial, then $n\ge k+1+\lceil\sqrt{k-2}\,\rceil$.
\end{proposition}
\begin{proof}
Let $f$ be a cordial labeling with $m$ zeros. By \eqref{eq:lower} and \eqref{eq:cordial}, $2(C-M)\le 2\cut_G(f)\le e+1$. By Lemma~\ref{lem:identity} this gives $m-M\le1$, which is statement (c) of Lemma~\ref{lem:criterion}.
\end{proof}

Proposition~\ref{prop:nec} is the necessary condition of~\cite[Proposition~3.4]{YoussefElsakhawai}. We have included a direct proof because the quantities $C$, $M$ and $m-M$ are used again below.

For sufficiency it is enough to find a balanced labeling whose cut size is exactly $\lceil e/2\rceil$, because then $2\cut_G(f)-e\in\{0,1\}$.

\section{Paired exchanges and exact interpolation}\label{sec:interp}

For a graph $H$ and a vertex $x$, let $N_H(x)$ be the set of neighbors of $x$. For distinct vertices $x,y$ define
\[
 D_H(x,y)=\abs{\bigl(N_H(x)\setminus\{y\}\bigr)\,\triangle\,\bigl(N_H(y)\setminus\{x\}\bigr)},
\]
where $A\triangle B=(A\setminus B)\cup(B\setminus A)$. The vertices counted by $D_H(x,y)$ are the \emph{exclusive neighbors} of the pair: those outside $\{x,y\}$ adjacent to exactly one of $x$ and $y$.

\begin{lemma}\label{lem:swap}
Let $f$ be a binary labeling of $H$, and let $f'$ be obtained from $f$ by interchanging the labels of $x$ and $y$. Then $\abs{\cut_H(f')-\cut_H(f)}\le D_H(x,y)$. If $f(x)\ne f(y)$ and $D_H(x,y)=1$, then $\abs{\cut_H(f')-\cut_H(f)}=1$.
\end{lemma}
\begin{proof}
If $f(x)=f(y)$, then $f'=f$. Suppose $f(x)\neq f(y)$. We examine each type of edge.

An edge not meeting $\{x,y\}$ keeps both of its end labels. The edge $xy$, if present, is cut before and after the interchange. If $z\notin\{x,y\}$ is adjacent to both $x$ and $y$, then $f(z)$ equals exactly one of the two distinct labels $f(x),f(y)$; so exactly one of $xz,yz$ is cut before the interchange, and for the same reason exactly one is cut after it. None of these edges contributes to the change.

If $z$ is an exclusive neighbor, then exactly one of $xz,yz$ is an edge. Its end in $\{x,y\}$ changes label while $z$ does not, so its contribution changes by exactly $+1$ or $-1$. The total change is therefore a sum of $D_H(x,y)$ terms, each equal to $\pm1$. This proves both statements.
\end{proof}

\begin{lemma}\label{lem:Dcomp}
For distinct vertices $x,y$ of $H$, $D_H(x,y)=D_{\Hc}(x,y)$.
\end{lemma}
\begin{proof}
A vertex $z\notin\{x,y\}$ is adjacent in $\Hc$ to precisely those of $x,y$ to which it is not adjacent in $H$. Hence it is adjacent to exactly one of them in $H$ if and only if it is adjacent to exactly one of them in $\Hc$.
\end{proof}

\begin{lemma}[Paired interpolation]\label{lem:interp}
Let $H$ have $n\ge4$ vertices, let $m=\lfloor n/2\rfloor$, and let $p,q$ be vertices with $D_H(p,q)=1$. Suppose the other vertices can be ordered $r_1,\dots,r_{n-2}$ so that
\[
 D_H(r_i,r_{i+1})\le 2\qquad(1\le i\le n-3).
\]
Let $\mathcal F$ be the set of labelings of $H$ with exactly $m$ zeros and with $f(p)\neq f(q)$. If $f,g\in\mathcal F$ and $t$ is an integer with $\cut_H(f)\le t\le\cut_H(g)$, then some $h\in\mathcal F$ has $\cut_H(h)=t$.
\end{lemma}
\begin{proof}
\emph{Step 1: two consecutive values for each word.} Let $\mathcal B$ be the set of binary words $b=b_1\cdots b_{n-2}$ with exactly $m-1$ zeros, and hence $n-m-1$ ones. For $b\in\mathcal B$ let $f_b^0$ and $f_b^1$ be the labelings that give $r_i$ the label $b_i$ for every $i$ and give $(p,q)$ the labels $(0,1)$ and $(1,0)$ respectively. Both lie in $\mathcal F$, and every member of $\mathcal F$ arises in this way from exactly one word and one orientation. Put
\[
 L(b)=\min\{\cut_H(f_b^0),\cut_H(f_b^1)\}.
\]
The labelings $f_b^0$ and $f_b^1$ differ by the interchange of the opposite labels of $p$ and $q$. Since $D_H(p,q)=1$, Lemma~\ref{lem:swap} shows that their cut sizes differ by exactly one. Thus
\begin{equation}\label{eq:pair}
 \{\cut_H(f_b^0),\cut_H(f_b^1)\}=\{L(b),L(b)+1\}.
\end{equation}

\emph{Step 2: one adjacent exchange moves $L$ by at most two.} Let $b'$ be obtained from $b$ by exchanging the letters in positions $i$ and $i+1$. For each fixed orientation $j\in\{0,1\}$, the labeling $f_{b'}^j$ is obtained from $f_b^j$ by interchanging the labels of $r_i$ and $r_{i+1}$. Since $D_H(r_i,r_{i+1})\le2$, Lemma~\ref{lem:swap} gives
\[
 \abs{\cut_H(f_{b'}^j)-\cut_H(f_b^j)}\le 2\qquad(j=0,1).
\]
Hence $\cut_H(f_{b'}^j)\ge\cut_H(f_b^j)-2\ge L(b)-2$ for both $j$, so $L(b')\ge L(b)-2$. Exchanging the roles of $b$ and $b'$ gives $L(b)\ge L(b')-2$. Therefore
\begin{equation}\label{eq:lip}
 \abs{L(b')-L(b)}\le 2 .
\end{equation}

\emph{Step 3: any two words are joined by adjacent exchanges.} Given $b\in\mathcal B$, move its first zero to position $1$ by successive exchanges with the ones to its left, then its second zero to position $2$, and so on. This reaches the word $0^{m-1}1^{n-m-1}$, and every intermediate word is in $\mathcal B$. Each exchange is reversible, so any two words of $\mathcal B$ are joined through this common word.

\emph{Step 4: no integer is skipped.} Write $f=f_b^i$ and $g=f_c^j$, and let $b=b^{(0)},b^{(1)},\dots,b^{(s)}=c$ be a sequence of words in which consecutive words differ by one adjacent exchange. Put $L_u=L(b^{(u)})$ and $I_u=\{L_u,L_u+1\}$. By \eqref{eq:pair}, every integer in $I_0\cup\dots\cup I_s$ is the cut size of a member of $\mathcal F$. By \eqref{eq:lip}, $\abs{L_{u+1}-L_u}\le2$, so $I_u\cup I_{u+1}$ is a set of consecutive integers: if $L_{u+1}=L_u+2$, it is $\{L_u,L_u+1,L_u+2,L_u+3\}$, the case $L_{u+1}=L_u-2$ is symmetric, and if $\abs{L_{u+1}-L_u}\le1$, the two sets overlap. By induction on $s$, the union $I_0\cup\dots\cup I_s$ is a set of consecutive integers. It contains $\cut_H(f)\in I_0$ and $\cut_H(g)\in I_s$, and so it contains $t$.
\end{proof}

\begin{remark}
The reserved pair is what makes the interpolation exact. With a single orientation, \eqref{eq:lip} alone would allow a step from $t-1$ to $t+1$. Such a step does occur; see Example~\ref{ex:dense}.
\end{remark}

We now check the hypotheses of Lemma~\ref{lem:interp} for consecutive vertices of a path power.

\begin{lemma}\label{lem:consec}
Let $G=P_n^k$. Then $D_G(i,i+1)\le2$ for $1\le i<n$. If $n\ge k+2$, then $D_G(1,2)=1$.
\end{lemma}
\begin{proof}
Let $z\notin\{i,i+1\}$. If $z<i$, then $z$ is adjacent to $i$ when $i-z\le k$ and to $i+1$ when $i+1-z\le k$. Exactly one of these holds only when $i-z=k$, that is, $z=i-k$. If $z>i+1$, then $z$ is adjacent to $i+1$ when $z-i-1\le k$ and to $i$ when $z-i\le k$. Exactly one of these holds only when $z=i+k+1$. So the only possible exclusive neighbors are $i-k$ and $i+k+1$, each counted only if it lies in $\{1,\dots,n\}$. This gives the first statement. For $i=1$ the first candidate $1-k$ is not a vertex, and the second candidate $k+2$ is a vertex because $n\ge k+2$.
\end{proof}

\subsection*{The common high labeling}
In both ranges the labeling of high cut size is the \emph{alternating labeling} $g$, with $g(i)=1$ for odd $i$ and $g(i)=0$ for even $i$. It has exactly $\lfloor n/2\rfloor=m$ zeros, and any two consecutive vertices have opposite labels.

\begin{lemma}\label{lem:alt}
The alternating labeling satisfies
\[
 \cut_G(g)=\Calt:=\sum_{\substack{1\le j\le k\\ j\ \mathrm{odd}}}(n-j)\ \ge\ \ceil{e/2}.
\]
\end{lemma}
\begin{proof}
An edge $\{i,i+j\}$ is cut by $g$ exactly when $j$ is odd, which gives the formula. The number of edges that are not cut is the corresponding sum over even $j$. Pair the distances $2r-1$ and $2r$ for $1\le r\le\lfloor k/2\rfloor$. Each pair contributes
\[
 (n-2r+1)-(n-2r)=1
\]
to the difference between cut and uncut edges. If $k$ is odd, the unpaired distance $k$ contributes $n-k>0$ more. Hence $\Calt-(e-\Calt)>0$, so $\Calt\ge e/2$. Since $\Calt$ is an integer, $\Calt\ge\lceil e/2\rceil$.
\end{proof}

\section{The dense range \texorpdfstring{$n\le2k$}{n <= 2k}}\label{sec:dense}

In this section $n\le 2k$ and $a\ge1$. The criterion itself is used only in the last step, so that the construction can be reused in Section~\ref{sec:defect}.

\subsection*{Structure of the complement}
From $n\le2k$ we get $k\ge\lceil n/2\rceil$, hence
\begin{equation}\label{eq:am}
 a=n-k-1\le n-\ceil{n/2}-1=m-1 .
\end{equation}
Also $a=n-k-1\le k-1$. Put
\[
 A=\{1,\dots,a\},\qquad I=\{a+1,\dots,k+1\},\qquad B=\{k+2,\dots,n\}.
\]
These sets partition $\{1,\dots,n\}$, with $\abs A=a$, $\abs B=n-k-1=a$ and $\abs I=k+1-a=n-2a\ge2$.

Let $ij$ be an edge of $\Gc$ with $i<j$. Then $j-i\ge k+1$, so $i\le n-k-1=a$ and $j\ge k+2$. Thus every edge of $\Gc$ joins $A$ to $B$, and every vertex of $I$ is isolated in $\Gc$. For $i\in A$,
\begin{equation}\label{eq:Ncomp}
 N_{\Gc}(i)=\{i+k+1,\dots,n\}.
\end{equation}

\subsection*{The reserved pair and the ordering}
Reserve $p=a$ and $q=a+1$. By \eqref{eq:Ncomp} and $a+k+1=n$, the vertex $p$ has the single neighbor $n$ in $\Gc$. Since $q\in I$, it has no neighbor in $\Gc$. By Lemma~\ref{lem:Dcomp},
\[
 D_G(p,q)=D_{\Gc}(p,q)=1 .
\]
List the remaining vertices in increasing order:
\[
 1,\dots,a-1,\ a+2,\dots,n .
\]
Two neighbors in this list are consecutive integers, and then $D_G\le2$ by Lemma~\ref{lem:consec}, except for the pair $(a-1,a+2)$, which occurs when $a\ge2$. By \eqref{eq:Ncomp}, $N_{\Gc}(a-1)=\{n-1,n\}$. Since $a\le k-1$, we have $a+1<a+2\le k+1$, so $a+2\in I$ is isolated in $\Gc$. Therefore
\[
 D_G(a-1,a+2)=D_{\Gc}(a-1,a+2)=2 .
\]
All hypotheses of Lemma~\ref{lem:interp} hold.

\subsection*{The low labeling}
Define $f$ as follows. Give label $0$ to every vertex of $A$ and label $1$ to every vertex of $B$. Give label $1$ to $q=a+1$. Of the remaining $\abs I-1=n-2a-1$ vertices of $I$, give label $0$ to exactly $m-a$ and label $1$ to the others. This is possible because $m-a\ge1$ by \eqref{eq:am}, and
\[
 (n-2a-1)-(m-a)=(n-m)-a-1\ge m-a-1\ge0 .
\]
The labeling $f$ has $a+(m-a)=m$ zeros, and $f(p)=0\ne1=f(q)$. Every edge of $\Gc$ joins $A$ to $B$ and is cut by $f$, so $\cut_{\Gc}(f)=M$. By \eqref{eq:comp},
\begin{equation}\label{eq:lowdense}
 \cut_G(f)=C-M .
\end{equation}
By \eqref{eq:lower} this is the smallest cut size of any balanced labeling.

\begin{proposition}\label{prop:dense}
If $n\ge4$, $2\le k\le n-1$, $n\le 2k$ and $n\ge k+1+\lceil\sqrt{k-2}\,\rceil$, then $P_n^k$ has a balanced labeling with cut size exactly $\lceil e/2\rceil$.
\end{proposition}
\begin{proof}
First, $a\ge1$: if $a=0$, then $a^2\ge k-2$ forces $k=2$ and $n=k+1=3$, contrary to $n\ge4$. So the construction above applies. By \eqref{eq:lowdense} and Lemma~\ref{lem:criterion}(d), the low labeling has cut size $C-M\le\lceil e/2\rceil$. By Lemma~\ref{lem:alt}, the alternating labeling has cut size at least $\lceil e/2\rceil$. It has $m$ zeros, and it gives opposite labels to the consecutive vertices $p$ and $q$. Lemma~\ref{lem:interp} with $t=\lceil e/2\rceil$ gives the result.
\end{proof}

\section{The sparse range \texorpdfstring{$n\ge2k+1$}{n >= 2k+1}}\label{sec:sparse}

Here $a=n-k-1\ge k$, so $a^2\ge k^2>k-2$ and the inequality of Theorem~\ref{thm:main} always holds. Also
\[
 m\ge k\qquad\text{and}\qquad n-m\ge k+1 ,
\]
because $m=\lfloor n/2\rfloor\ge\lfloor(2k+1)/2\rfloor=k$ and $n-m=\lceil n/2\rceil\ge k+1$.

Reserve $p=1$ and $q=2$, and order the remaining vertices as $3,4,\dots,n$. Since $n\ge k+2$, Lemma~\ref{lem:consec} gives $D_G(1,2)=1$ and $D_G(i,i+1)\le2$. The hypotheses of Lemma~\ref{lem:interp} hold.

\subsection*{The low labeling}
Start with the labeling $f_0$ that is $0$ on $1,\dots,m$ and $1$ on $m+1,\dots,n$. For $1\le j\le k$, an edge $\{i,i+j\}$ is cut by $f_0$ exactly when $i\le m<i+j$, that is, when $m-j+1\le i\le m$. Since $j\le k\le m$, these values of $i$ are all at least $1$, and $i+j\le m+k\le n$. So exactly $j$ edges of distance $j$ are cut, and
\begin{equation}\label{eq:f0}
 \cut_G(f_0)=\sum_{j=1}^{k}j=\frac{k(k+1)}2 .
\end{equation}

In $f_0$ the vertices $1$ and $2$ have the same label, because $m\ge k\ge2$. Let $f$ be obtained from $f_0$ by interchanging the labels of $1$ and $m+1$. Then $f$ has $m$ zeros, $f(1)=1$ and $f(2)=0$.

\begin{lemma}\label{lem:lowsparse}
One has $\displaystyle\cut_G(f)=\frac{k(k+1)}2+k$.
\end{lemma}
\begin{proof}
We show that the interchange increases the cut size by $k$. In both cases below, the vertex $m+1$ has the $k$ neighbors $m+1-k,\dots,m$ on its left, all labeled $0$ by $f_0$, and its neighbors on its right are labeled $1$.

\emph{Case $m\ge k+1$.} Then $n\ge 2k+2$ and $n-m\ge k+1$, so $m+1$ has exactly $k$ neighbors $m+2,\dots,m+1+k$ on its right. The vertex $1$ has the $k$ neighbors $2,\dots,k+1$, all labeled $0$ by $f_0$ because $k+1\le m$. The vertices $1$ and $m+1$ are not adjacent, since their distance is $m\ge k+1$, so the effects of the two label changes add. Changing the label of $1$ from $0$ to $1$ cuts $k$ new edges. Changing the label of $m+1$ from $1$ to $0$ removes the $k$ cut edges on its left and creates $k$ cut edges on its right, a net change of $0$. The total change is $k$.

\emph{Case $m=k$.} Then $n\ge2k+1$ and $\lfloor n/2\rfloor=k$ give $n=2k+1$. The vertex $k+1$ has the $k$ neighbors $1,\dots,k$ on its left and the $k$ neighbors $k+2,\dots,2k+1$ on its right. The vertex $1$ has the neighbors $2,\dots,k+1$. The edge $\{1,k+1\}$ is cut before and after the interchange and contributes no change. The other $k-1$ edges at $1$ lead to $2,\dots,k$, all labeled $0$; they become cut, a change of $+(k-1)$. The other $k-1$ edges from $k+1$ to the left lead to $2,\dots,k$, all labeled $0$; they stop being cut, a change of $-(k-1)$. The $k$ edges from $k+1$ to the right lead to vertices labeled $1$; they become cut, a change of $+k$. The total change is $(k-1)-(k-1)+k=k$.
\end{proof}

From \eqref{eq:e} and Lemma~\ref{lem:lowsparse},
\begin{align}
 e-2\cut_G(f)&=kn-\frac{k(k+1)}2-k(k+1)-2k\notag\\
 &=k\left(n-\frac{3(k+1)}2-2\right)=k\left(n-\frac{3k+7}2\right).\label{eq:gap}
\end{align}
So $\cut_G(f)\le e/2$ whenever $n\ge(3k+7)/2$. If $k\ge5$, this holds throughout the range $n\ge2k+1$, because
\[
 2k+1-\frac{3k+7}2=\frac{k-5}2\ge0 .
\]
For $k=2$, $3$ and $4$ the bound $(3k+7)/2$ equals $13/2$, $8$ and $19/2$, so the condition is $n\ge7$, $n\ge8$ and $n\ge10$ respectively. The pairs with $n\ge 2k+1$ that are not covered are therefore
\begin{equation}\label{eq:four}
 (n,k)\in\{(5,2),\ (6,2),\ (7,3),\ (9,4)\}.
\end{equation}

\begin{proposition}\label{prop:sparse}
If $k\ge2$, $n\ge2k+1$ and $(n,k)$ is not one of the four pairs in \eqref{eq:four}, then $P_n^k$ has a balanced labeling with cut size exactly $\lceil e/2\rceil$.
\end{proposition}
\begin{proof}
The low labeling $f$ has $m$ zeros, gives opposite labels to $1$ and $2$, and has cut size at most $e/2\le\lceil e/2\rceil$. The alternating labeling has the same two properties, and its cut size is at least $\lceil e/2\rceil$ by Lemma~\ref{lem:alt}. Apply Lemma~\ref{lem:interp} with $t=\lceil e/2\rceil$.
\end{proof}

\section{The four small pairs and the proof of Theorem \ref{thm:main}}\label{sec:small}

For the pairs in \eqref{eq:four} we write a labeling as the word $f(1)f(2)\cdots f(n)$. The third column of Table~\ref{tab:small} lists, for $j=1,\dots,k$ in turn, the number of positions $i$ with $f(i)\ne f(i+j)$.

\begin{table}[ht]
\centering
\caption{Cordial labelings for the four remaining pairs.}\label{tab:small}
\begin{tabular}{@{}cccccc@{}}
\toprule
$(n,k)$ & word & cut edges at distance $1,\dots,k$ & zeros, ones & $\cut_G$ & $e-\cut_G$\\
\midrule
$(5,2)$ & $\w{00111}$ & $1,2$ & $2,3$ & $3$ & $4$\\
$(6,2)$ & $\w{001011}$ & $3,2$ & $3,3$ & $5$ & $4$\\
$(7,3)$ & $\w{0010111}$ & $3,2,2$ & $3,4$ & $7$ & $8$\\
$(9,4)$ & $\w{000111011}$ & $3,4,4,2$ & $4,5$ & $13$ & $13$\\
\bottomrule
\end{tabular}
\end{table}

To allow a direct check, here are the cut edges, grouped by distance.
\begin{itemize}[leftmargin=1.6em]
\item $(5,2)$: distance $1$: $\{2,3\}$; distance $2$: $\{1,3\},\{2,4\}$.
\item $(6,2)$: distance $1$: $\{2,3\},\{3,4\},\{4,5\}$; distance $2$: $\{1,3\},\{4,6\}$.
\item $(7,3)$: distance $1$: $\{2,3\},\{3,4\},\{4,5\}$; distance $2$: $\{1,3\},\{4,6\}$; distance $3$: $\{2,5\},\{4,7\}$.
\item $(9,4)$: distance $1$: $\{3,4\},\{6,7\},\{7,8\}$; distance $2$: $\{2,4\},\{3,5\},\{5,7\},\{7,9\}$; distance $3$: $\{1,4\},\{2,5\},\{3,6\},\{4,7\}$; distance $4$: $\{1,5\},\{2,6\}$.
\end{itemize}
In every row the two vertex counts differ by at most one and the two edge counts differ by at most one, so all four labelings are cordial.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Necessity is Proposition~\ref{prop:nec}. For sufficiency, let $n\ge4$, $2\le k\le n-1$ and $n\ge k+1+\lceil\sqrt{k-2}\,\rceil$. Exactly one of $n\le2k$ and $n\ge2k+1$ holds. If $n\le 2k$, Proposition~\ref{prop:dense} gives a balanced labeling with cut size $\lceil e/2\rceil$. If $n\ge2k+1$, either Proposition~\ref{prop:sparse} does so, or $(n,k)$ is one of the four pairs in \eqref{eq:four} and Table~\ref{tab:small} gives a cordial labeling. A balanced labeling with cut size $\lceil e/2\rceil$ satisfies $2\cut_G(f)-e\in\{0,1\}$ and is cordial by \eqref{eq:cordial}.
\end{proof}

\begin{remark}
The order $n=3$ is excluded from the statement, as in~\cite{YoussefElsakhawai}. For $n=3$ and $k=2$ the inequality holds with equality, and $P_3^2=K_3$ has the cordial labeling $\w{011}$.
\end{remark}

\section{The non-cordial powers}\label{sec:defect}

\begin{proof}[Proof of Theorem~\ref{thm:defect}]
Suppose that $n<k+1+\lceil\sqrt{k-2}\,\rceil$. By Lemma~\ref{lem:criterion}, $a^2<k-2$ and $m-M\ge2$. For every balanced labeling $f$, \eqref{eq:lower} and Lemma~\ref{lem:identity} give
\[
 \cut_G(f)-\bigl(e-\cut_G(f)\bigr)=2\cut_G(f)-e\ge2(C-M)-e=m-M\ge2 .
\]
So the difference of the edge label counts is at least $m-M=\lfloor n/2\rfloor-a(a+1)/2$ in absolute value. It remains to attain this bound.

If $a=0$, then $G=K_n$ and $M=0$. Every balanced labeling has cut size $C=C-M$ and attains the bound.

If $a\ge1$, then $a\le a^2<k-2$, so $n=k+1+a<2k-1$. Hence $n\le2k$, and the low labeling of Section~\ref{sec:dense} is available. By \eqref{eq:lowdense} its cut size is $C-M$, and it attains the bound.
\end{proof}

In the abstract this minimum is written as $\lfloor n/2\rfloor-\binom{n-k}2$; the two forms agree because $a(a+1)/2=\binom{a+1}2$ and $a+1=n-k$.

The dense construction does not need the criterion until its last step, so it also describes an interval of attainable cut sizes.

\begin{corollary}\label{cor:spectrum}
Let $n\ge4$ and $k+2\le n\le2k$. The least cut size of a balanced labeling of $P_n^k$ is $C-M$, and every integer $t$ with $C-M\le t\le\Calt$ is the cut size of some balanced labeling.
\end{corollary}
\begin{proof}
The condition $n\ge k+2$ says $a\ge1$. The first statement is \eqref{eq:lower} together with \eqref{eq:lowdense}. For the second, apply Lemma~\ref{lem:interp} to the low labeling and the alternating labeling of Section~\ref{sec:dense}.
\end{proof}

\section{Constructive form and worked examples}\label{sec:construct}

The proof gives a finite procedure for every admissible pair $(n,k)$ outside Table~\ref{tab:small}.
\begin{enumerate}[leftmargin=2.2em]
\item If $n\le2k$, take the low labeling of Section~\ref{sec:dense} and reserve $(a,a+1)$. If $n\ge2k+1$, take the low labeling of Section~\ref{sec:sparse} and reserve $(1,2)$.
\item Delete the reserved pair from the low labeling and from the alternating labeling. This leaves two words of length $n-2$ with $m-1$ zeros each.
\item Transform the first word into the second by adjacent exchanges. At each word, compute the cut size for both orientations of the reserved pair.
\item Stop as soon as one of the two cut sizes equals $\lceil e/2\rceil$.
\end{enumerate}
Lemma~\ref{lem:interp} guarantees that step~(4) is reached. Sorting a word with $m-1$ zeros and $n-m-1$ ones takes at most $(m-1)(n-m-1)$ adjacent exchanges, so passing through the sorted word uses at most $2(m-1)(n-m-1)$ exchanges in all.

\begin{example}[Dense range: $n=15$, $k=10$]\label{ex:dense}
Here $a=4$ and $a^2=16\ge8=k-2$, so the criterion holds. Further,
\[
 m=7,\quad C=7\cdot8=56,\quad M=\tfrac{4\cdot5}2=10,\quad e=150-55=95,\quad \ceil{e/2}=48 .
\]
The partition is $A=\{1,2,3,4\}$, $I=\{5,\dots,11\}$, $B=\{12,13,14,15\}$, and the reserved pair is $(4,5)$. Since $m-a=3$, we give label $0$ to $6,7,8$ and label $1$ to $9,10,11$. Table~\ref{tab:dense} follows the exchanges, with the reserved labels underlined. The low cut size is $C-M=46$.

\begin{table}[ht]
\centering
\caption{Exchanges for $n=15$, $k=10$. The target cut size is $48$.}\label{tab:dense}
\begin{tabular}{@{}lcccc@{}}
\toprule
exchange & $(4,5)=(0,1)$ & cut & $(4,5)=(1,0)$ & cut\\
\midrule
start & $\w{000\underline{01}0001111111}$ & $46$ & $\w{000\underline{10}0001111111}$ & $47$\\
$8\leftrightarrow9$ & $\w{000\underline{01}0010111111}$ & $46$ & $\w{000\underline{10}0010111111}$ & $47$\\
$7\leftrightarrow8$ & $\w{000\underline{01}0100111111}$ & $46$ & $\w{000\underline{10}0100111111}$ & $47$\\
$6\leftrightarrow7$ & $\w{000\underline{01}1000111111}$ & $46$ & $\w{000\underline{10}1000111111}$ & $47$\\
$3\leftrightarrow6$ & $\w{001\underline{01}0000111111}$ & $\mathbf{48}$ & $\w{001\underline{10}0000111111}$ & $49$\\
\bottomrule
\end{tabular}
\end{table}

The last exchange involves the pair $(a-1,a+2)=(3,6)$ that straddles the reserved vertices. In each fixed orientation it changes the cut size by two, from $46$ to $48$ and from $47$ to $49$. A single orientation would therefore miss a value; the two orientations together give $46,47,48,49$.

The final labeling can be checked in the complement, whose edges are the pairs at distance at least $11$. The vertices labeled $0$ are $1,2,4,6,7,8,9$. Vertex $1$ is joined in $\Gc$ to $12,\dots,15$, giving $4$ cut edges; vertex $2$ to $13,14,15$, giving $3$; vertex $3$, labeled $1$, to $14,15$, giving $0$; and vertex $4$ to $15$, giving $1$. So $\cut_{\Gc}=8$ and $\cut_G=56-8=48$. The edge label counts are $48$ and $47$.
\end{example}

\begin{example}[Sparse range: $n=12$, $k=5$]\label{ex:sparse}
Here $n\ge2k+1$, $m=6$, $e=60-15=45$ and $\lceil e/2\rceil=23$. The low labeling is obtained from $\w{000000111111}$ by interchanging the labels of $1$ and $7$, and its cut size is $15+5=20$ by Lemma~\ref{lem:lowsparse}. Table~\ref{tab:sparse} gives the exchanges.

\begin{table}[ht]
\centering
\caption{Exchanges for $n=12$, $k=5$. The target cut size is $23$.}\label{tab:sparse}
\begin{tabular}{@{}lcccc@{}}
\toprule
exchange & $(1,2)=(1,0)$ & cut & $(1,2)=(0,1)$ & cut\\
\midrule
start & $\w{\underline{10}0000011111}$ & $20$ & $\w{\underline{01}0000011111}$ & $21$\\
$7\leftrightarrow8$ & $\w{\underline{10}0000101111}$ & $21$ & $\w{\underline{01}0000101111}$ & $20$\\
$6\leftrightarrow7$ & $\w{\underline{10}0001001111}$ & $21$ & $\w{\underline{01}0001001111}$ & $22$\\
$5\leftrightarrow6$ & $\w{\underline{10}0010001111}$ & $22$ & $\w{\underline{01}0010001111}$ & $\mathbf{23}$\\
\bottomrule
\end{tabular}
\end{table}

The word $\w{010010001111}$ has $6$ zeros and $6$ ones. Its cut edges at distances $1,2,3,4,5$ number $5,5,4,5,4$, for a total of $23$. The edge label counts are $23$ and $22$.
\end{example}

\begin{example}[A non-cordial power: $n=16$, $k=12$]
Here $a=3$ and $a^2=9<10=k-2$, so $P_{16}^{12}$ is not cordial. Theorem~\ref{thm:defect} gives the least difference of edge label counts as $8-6=2$. Indeed $C=64$, $M=6$ and $e=120-6=114$. The low labeling $\w{0001000001111111}$ has cut size $64-6=58$, so the edge label counts are $58$ and $56$.
\end{example}

\section{Scope}\label{sec:scope}

Theorem~\ref{thm:main} settles the conjecture of Youssef and Elsakhawai exactly as they state it, for all $n\ge4$ and $2\le k\le n-1$. The cases $2\le k\le9$ were known from~\cite{SeoudMaqsoud,YoussefElsakhawai}; the proof here is uniform in $k$ and does not rely on them. The necessary condition is also due to~\cite{YoussefElsakhawai}.

The results concern powers of a single path. We do not treat powers of cycles, or joins and unions of path powers. Corollary~\ref{cor:spectrum} describes an interval of attainable cut sizes in the dense range; we do not claim that $\Calt$ is the largest cut size of a balanced labeling, and we do not determine the complete set of attainable cut sizes.

Lemma~\ref{lem:interp} is stated for an arbitrary graph. It applies whenever a graph has a pair of vertices with exactly one exclusive neighbor and an ordering of the other vertices in which neighbors in the order have at most two.

\end{document}